\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\e}{\mathrm e}
\newcommand{\tr}{\operatorname{tr}}
\title{A nearly cubic vertex lower bound for Laplacian peak state transfer}
\author{Tualatin Kerman (project director and submitter)\\
\small Research, proof and formalization generated by AI}
\date{28 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that an unweighted, finite, simple connected graph admitting
exact peak state transfer with respect to its combinatorial Laplacian
between vertices at distance $d\ge4$ has at least
\[
 \frac{d^3}{28\e^2\bigl(1+2\log(1+9\log d)\bigr)}
\]
vertices. In particular the number of vertices, and hence the number of
edges up to an additive one, is $\Omega(d^3/\log\log d)$.
The main ingredients are a positive real resolvent bound from a
conserved two-source current, and a Chebyshev extrapolation argument
forcing a positive heat-kernel average when the active spectrum lies
on a lattice. A rational moment-matrix argument gives the integrality
of the active spectrum. The result has been independently formalized
in Lean 4 with Mathlib.
\end{abstract}

\section{Introduction}
For a finite simple connected graph $G=(V,E)$ let $L=D-A$ be its
combinatorial Laplacian, where $A$ is the adjacency matrix and $D$ the
diagonal degree matrix. Write $n=|V|$, $m=|E|$, and let $u,v$ be distinct
vertices with graph distance $d=d_G(u,v)$. The real spectral resolution
$L=\sum_{\lambda}\lambda E_{\lambda}$ defines
\[
 c_{\lambda}=(E_{\lambda})_{vu},\qquad
 S=\{\lambda:c_{\lambda}\ne0\},\qquad B_{uv}=\sum_{\lambda\in S}|c_{\lambda}|.
\]
Exact peak state transfer occurs if
$|(\e^{itL})_{vu}|=B_{uv}$ at some time $t>0$. This is the definition introduced by Coutinho, Guo and Schmeits~\cite{CGS} and used by Osborne and Houck~\cite{OH}; replacing $t$ by $-t$ leaves the
modulus unchanged. It differs from perfect transfer, which requires
modulus one.

Coutinho, Guo and Schmeits ask for lower bounds on the graph size in Open Problem 7.2 of~\cite{CGS}. Osborne and Houck give the general bound $m\ge d(d+1)/4$ (Theorem 4.3) and a $\Theta(d^5)$-edge construction (Theorem 4.11) for Laplacian peak transfer~\cite{OH}. Earlier cubic edge bounds for adjacency periodicity~\cite{C} and the recent quadratic-vertex, cubic-edge optimal adjacency perfect-transfer families~\cite{CCS} involve a different Hamiltonian, so do not provide the bound sought here. We improve the general lower bound to
nearly cubic in the number of vertices, with no degree, regularity,
or equitability requirement. This does not close the gap to the
quintic upper bound.
\begin{theorem}\label{thm:main}
For every such graph with exact Laplacian peak transfer and $d\ge4$,
\[
 n\ge\frac{d^3}{28\e^2(1+2\log(1+9\log d))}.
\]
Consequently $m+1$ satisfies the same inequality.
\end{theorem}

\section{Active spectrum and integer spacing}
The Laplacian is positive semidefinite. Its kernel is the span of the
constant vector, since $G$ is connected. Thus $c_0=1/n$, and
$\sum_{\lambda\in S}c_{\lambda}=0$ for $u\ne v$. If $q_{xi}$ are the
entries of a real orthogonal eigenbasis, then grouping repeated
eigenvalues and applying Cauchy--Schwarz gives
\[
 B_{uv}\le \sum_i|q_{vi}q_{ui}|\le
 \Big(\sum_i q_{vi}^2\Big)^{1/2}
 \Big(\sum_i q_{ui}^2\Big)^{1/2}=1.
\]

The integrality assertion below is known from the spectral characterization in Corollary 5.5 of~\cite{CGS} (arXiv v4). We include an independent rational-moment proof to make the Lean verification self-contained.

\begin{lemma}\label{lem:integer}
At exact peak transfer every $\lambda\in S$ is a nonnegative integer.
\end{lemma}
\begin{proof}
The equality case of the triangle inequality for the terms
$c_\lambda\e^{it\lambda}$ forces all nonzero terms to have the same
complex argument. The positive term at $\lambda=0$ fixes that argument
to zero, so $t\lambda\in\pi\Z$. Hence $S\subseteq\gamma\N$ with
$\gamma=\pi/t>0$. (Here $\N$ includes zero.)

We show that the sum of the distinct active eigenvalues is rational
without assuming that all eigenvalues are active. Enumerate them as
$r_1,\ldots,r_k$ with nonzero coefficients $c_i$. The moments
$a_j=(L^j)_{vu}=\sum_i c_i r_i^j$ are integers. Let
$W_{ij}=r_i^{j-1}$ be the square Vandermonde matrix, and define two
rational Hankel matrices
\[
 (H_0)_{ij}=a_{i+j-2},\qquad (H_1)_{ij}=a_{i+j-1}.
\]
By distinctness of the $r_i$ and nonvanishing of the $c_i$, $W$ and
$H_0=W^\top\operatorname{diag}(c_i)W$ are invertible.
Also $H_1=W^\top\operatorname{diag}(c_i r_i)W$. It follows that
\[
 \sum_i r_i=\tr(H_0^{-1}H_1)\in\Q,
\]
by similarity to $\operatorname{diag}(r_i)$. At least one $r_i>0$:
otherwise $S=\{0\}$ contradicts $\sum c_\lambda=0$. Writing
$r_i=\gamma j_i$ for $j_i\in\N$ therefore shows that
$\gamma=(\sum_i r_i)/(\sum_i j_i)$ is rational. Each $r_i$ is a root of
the monic integral characteristic polynomial of $L$, and thus,
being rational and an algebraic integer, belongs to $\Z$.
\end{proof}

\section{An off-diagonal positive resolvent bound}
Let $R_\sigma=(L+\sigma I)^{-1}$ for $\sigma>0$. Write
$f=\sigma R_\sigma e_u$, $g=\sigma R_\sigma e_v$, and $s=f+g$.
Both $f,g$ are strictly positive and each sums to one. One way to see
positivity is to use the expansion of the heat kernel:
for $b\ge\max_x D_{xx}$, the matrix $bI-L$ is entrywise nonnegative,
so $\e^{-tL}=\e^{-bt}\e^{t(bI-L)}$ is entrywise positive for $t>0$
by connectedness. The resolvent is its integral against
$\e^{-\sigma t}$. The row sums equal $1/\sigma$, as follows also
by applying $(L+\sigma I)$ to the constant vector.

For each unoriented edge, count an oriented version $xy$ once.
With $\psi_x=f_x/s_x$ define the antisymmetric current
\[
 J_{xy}=f_xg_y-g_xf_y=s_xs_y(\psi_x-\psi_y).
\]
From $(L+\sigma I)f=\sigma e_u$ and
$(L+\sigma I)g=\sigma e_v$, the divergence is
$\sum_{y\sim x}J_{xy}=\sigma f_v(\mathbf 1_{x=u}-\mathbf 1_{x=v})$,
using $f_v=g_u$ by symmetry. Therefore
\[
 \sum_{xy\in E}s_xs_y(\psi_x-\psi_y)^2
 =\sigma f_v(\psi_u-\psi_v)\le\sigma f_v.\tag{1}
\]

\begin{lemma}\label{lem:res}
For any finite simple connected graph and distinct vertices at
distance $d$, $\sigma^2R_\sigma(v,u)d^3\le4$.
\end{lemma}
\begin{proof}
Use layers $V_i=\{x:\min(d_G(u,x),d)=i\}$, $0\le i\le d$.
Set $A_i=\sum_{x\in V_i}s_x$, so $A_i>0$ and $\sum_i A_i=2$.
Edges connect only the same or adjacent layers. Set
\[
 \omega_i=\frac{(A_i A_{i+1})^{-1}}
 {\sum_{j=0}^{d-1}(A_j A_{j+1})^{-1}},\qquad 0\le i<d.
\]
Choose a function $\phi$ constant on layers which decreases from
one at $u$ to zero at $v$, with increments $\omega_i$.
Since the graph is simple,
\[
 \sum_{xy\in E}s_xs_y(\phi_x-\phi_y)^2
 \le\sum_{i=0}^{d-1} A_i A_{i+1}\omega_i^2
 =\frac{1}{\sum_i (A_i A_{i+1})^{-1}}\le\frac4{d^3}.\tag{2}
\]
For the last inequality use
$\sum_i\sqrt{A_i A_{i+1}}\le\sum_i A_i=2$ by arithmetic--geometric
mean, and Jensen's inequality for $x\mapsto x^{-2}$.
Discrete summation by parts using the current divergence gives
\[\sum_{xy\in E}J_{xy}(\phi_x-\phi_y)=\sigma f_v.\]
Weighted Cauchy--Schwarz applied to (1) and (2) implies
$(\sigma f_v)^2\le(\sigma f_v)4/d^3$. Positivity and
$f_v=\sigma R_\sigma(v,u)$ yield the result.
\end{proof}

\section{A positive heat window on a spectral lattice}
\begin{lemma}\label{lem:window}
Suppose $S\subseteq\gamma\N$ for $\gamma>0$ and $n\ge5$.
Set $J=\lceil3\log n\rceil$, $T=1+2\log J$ and $\sigma=\gamma/T$.
Then
\[
 n\sigma R_\sigma(v,u)\ge\frac1{7\e^2}.
\]
\end{lemma}
\begin{proof}
Put $K(t)=(\e^{-tL})_{vu}\ge0$. With $x=\e^{-s}$, the polynomial
\[
 P(\e^{-s})=\frac nT\int_s^{s+T}K(y/\gamma)\,dy
\]
has constant coefficient 1 and sum of absolute coefficients at most
$n$. Indeed for each frequency $j\gamma$ with $j>0$ the coefficient
is $nc_{j\gamma}(1-\e^{-jT})/(jT)$, whose averaging factor is in
$[0,1]$. Let $Q$ be its truncation through degree $J$.
For $x\in[\e^{-T},\e^{-1}]$, $|P(x)-Q(x)|\le n\e^{-J}\le n^{-2}$.
Also $Q(0)=1$.

The affine image of this interval on $[-1,1]$ sends zero to an
exterior point with absolute value $(J^2+1)/(J^2-1)$.
By the Chebyshev extremal property for degree at most $J$,
\[
 \max_{x\in[\e^{-T},\e^{-1}]}|Q(x)|\ge
 \frac1{T_J((J^2+1)/(J^2-1))}.
\]
The denominator is
$\cosh\bigl(J\log((J+1)/(J-1))\bigr)<5$:
$J\ge5$ and the logarithm inequality $\log y\le y-1$ gives
$J\log((J+1)/J)+J\log(J/(J-1))\le1+J/(J-1)\le9/4$,
with $\cosh(9/4)<5$. Hence some $s\in[1,T]$ has
$P(\e^{-s})\ge1/5-n^{-2}\ge1/7$, using nonnegativity of $P$.

Finally the spectral resolvent identity, equivalently termwise
integration, gives
\[
 n\sigma R_\sigma(v,u)=\frac nT\int_0^\infty\e^{-y/T}K(y/\gamma)\,dy.
\]
The integrand is nonnegative, and $\e^{-y/T}\ge\e^{-2}$ for
$y\in[s,s+T]$. Restriction to that interval proves the lower bound.
\end{proof}

\section{Proof of the main theorem}
By Lemmas~\ref{lem:res} and~\ref{lem:window},
\[
 \frac1{7\e^2}\le n\sigma R_\sigma(v,u)
 \le\frac{4n}{\sigma d^3},
\]
and so $n\ge\gamma d^3/(28\e^2T)$. For exact peak transfer choose
$\gamma=1$ by Lemma~\ref{lem:integer}. A shortest path gives $n\ge d+1$,
so $n\ge5$ under the hypothesis $d\ge4$.
If $n\ge d^3$, Theorem~\ref{thm:main} follows immediately; otherwise
$J\le1+9\log d$, so $T\le1+2\log(1+9\log d)$.
The claimed inequality follows in both cases. Connectedness gives
$m+1\ge n$. \qed

\section{Formal verification and scope}
The proof has been independently formalized in Lean~4.34.1 with
Mathlib~4.34.1. The final declaration
\texttt{PeakDotReview.exactLaplacianPeakVertexBound} in
\texttt{GraphEvolution.lean} uses Mathlib's actual complex matrix
exponential of $(it)L$ and the grouped spectral projection entries
of the real Laplacian. The graph resolvent estimate, positive heat
window, matrix spectral identities, integrality via rational moments,
and triangle-equality phase test are included. No spectral bridge is
left as an assumed axiom. The companion declaration
\texttt{exactLaplacianPeakEdgeBound} follows from connectedness.
All printed axiom dependencies are standard Lean axioms. The complete
Lean sources and reproducibility instructions accompany the draft.

This is a lower bound, not an exact characterization of the minimum
graph size. In particular neither a log-free cubic vertex lower bound
nor a quintic general edge lower bound is asserted here. The work was
generated by AI, with the named project director organizing the
computational research; no claim of human-authored mathematical
proof or external peer review is made.

\end{document}